\documentclass[11pt,letterpaper]{article}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{geometry}
\usepackage{xcolor}
\usepackage[hypertexnames=false]{hyperref}
\usepackage{cleveref}

\makeatletter
\@ifpackagelater{cleveref}{2012/02/15}{%
  \@ifpackagelater{cleveref}{2012/02/16}{}{%
    \@ifpackagelater{hyperref}{2012/02/06}{%
      \@ifpackagelater{hyperref}{2012/02/07}{}{%
        \let\paper@old@cref@thmoptarg\cref@thmoptarg
        \def\cref@thmoptarg[#1]#2#3#4{%
          \let\dth@counter\@empty
          \paper@old@cref@thmoptarg[#1]{#2}{#3}{#4}}%
      }%
    }{}%
  }%
}{}%
\makeatother

\hypersetup{
  colorlinks=true,
  linkcolor=black,
  citecolor=black,
  urlcolor=black,
  pdfauthor={Guorong Gao and Mingze Li},
  pdftitle={The order of the Fischer--Matou\v{s}ek triangle problem},
  pdfsubject={Extremal graph theory},
  pdfkeywords={tripartite graph, four-cycle, Natarajan dimension, finite Heisenberg group}
}

\makeatletter
\renewenvironment{proof}[1][\proofname]{%
  \par\pushQED{\qed}\normalfont
  \topsep6\p@\@plus6\p@\relax
  \trivlist
  \item[\hskip\labelsep\normalfont\bfseries #1\@addpunct{.}]\ignorespaces
}{%
  \popQED\endtrivlist\@endpefalse
}
\makeatother

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}

\let\le\leqslant
\let\ge\geqslant

\newenvironment{paperabstract}
  {\begin{abstract}}
  {\end{abstract}}

\title{The order of the Fischer--Matou\v{s}ek triangle problem}
\author{%
Guorong Gao\thanks{School of Mathematics and Statistics, Fuzhou University,
Fuzhou, China. E-mail: \href{mailto:grgao@fzu.edu.cn}{grgao@fzu.edu.cn}.}
\and
Mingze Li\thanks{School of Mathematical Sciences, University of Science and
Technology of China, Hefei, Anhui 230026, China.
E-mail: \href{mailto:lmz10@mail.ustc.edu.cn}{lmz10@mail.ustc.edu.cn}.}}

\date{}

\begin{document}

\maketitle

\begingroup
\renewcommand{\thefootnote}{}
\begin{NoHyper}
\end{NoHyper}
\endgroup

\begin{paperabstract}
Fischer and Matou\v{s}ek asked how many triangles a tripartite graph can
contain if each part has $m$ vertices and every two parts induce a
$C_4$-free graph. We prove that the maximum is $\Theta(m^{7/4})$.
\end{paperabstract}

\section{Introduction}

A tripartite graph with parts $A,B,C$ is \emph{admissible} if every two
parts induce a $C_4$-free graph. Four-cycles meeting all three parts are allowed.
Let $T(m,\ell)$ denote the maximum number of triangles in an admissible
graph with part sizes $m,m,\ell$, and put $T_3(m):=T(m,m)$.

In 2001, Fischer and Matou\v{s}ek~\cite{FM} asked for the order of
$T_3(m)$ in their study of families of bounded Natarajan dimension.
They proved that
\[
 (1-o(1))m^{3/2}\le T_3(m)\le m^{7/4}+O(m^{3/2}).
\]
For the lower bound, they joined one vertex of $C$ to both sides of a
$C_4$-free bipartite graph with $(1-o(1))m^{3/2}$ edges. Each edge of
this graph gives one triangle.

In 2018, Coulter, Matthews, and Timmons~\cite{CMT} used planar
polynomials to improve the lower bound to $(1-o(1))m^{5/3}$.
Fang and Xu~\cite{FX} subsequently obtained $(1-o(1))m^{17/10}$.
For each odd prime power $q$, their respective constructions give
\[
 T_3(q^6)\ge q^6(q^3-1)(q+1)
 \qquad\text{and}\qquad T_3(q^{10})\ge q^{17}+q^{15}.
\]
We show that the upper bound of Fischer and Matou\v{s}ek has the
correct order of magnitude.

\begin{theorem}
\label{thm:main}
As $m\to\infty$,
\[
 (2^{-9/4}-o(1))m^{7/4}\le T_3(m)\le m^{7/4}+O(m^{3/2}).
\]
\end{theorem}

The construction has about $q^4/2$ vertices in each part. We put
$\Theta(q^6)$ edges between $A$ and $B$ so that each lies in
$\Theta(q)$ triangles. The difficulty is that the ends of such an edge
must have many common neighbours in $C$, whereas two vertices of $A$ or
two vertices of $B$ may have at most one.

We divide each part into blocks. For two vertices in distinct blocks
of $A\cup B$, the equation for a common neighbour in $C$ determines
its block unless a certain quadratic form vanishes. Within $A$ or
within $B$ the form vanishes only at the origin, which gives no common
neighbour. Across $A$ and $B$ it vanishes on two lines. We use one
of these lines to choose edges whose ends have a common neighbour
in all but one block of $C$.

The same construction gives the order of $T(m,\ell)$ throughout the
range $1\le\ell\le m$.

\begin{corollary}
\label{cor:parts}
Uniformly for $1\le\ell\le m$, we have
\[
 T(m,\ell)=\Theta\bigl(m^{3/2}+\ell m^{3/4}\bigr).
\]
\end{corollary}

For small $\ell$, the first term comes from the construction of Fischer
and Matou\v{s}ek. How many more triangles can the other $\ell-1$ vertices
contribute? We give bounds for this excess in Theorem~\ref{thm:small}.
In particular, if $m=p^2+p+1$ for a sufficiently large prime power $p$,
we determine $T(m,\ell)$ exactly for $\ell\le4p-1$.

We now return to the question about families of words that led
Fischer and Matou\v{s}ek to the triangle problem. Write $[m]:=\{1,\ldots,m\}$. A family of words in $[m]^k$
\emph{shatters} a set of coordinates in the sense of
Natarajan~\cite{Nat} if one can choose two distinct letters at each of
these coordinates so that every combination of the chosen letters occurs
in the projection of the family. The \emph{Natarajan dimension} is the
largest size of a shattered set. For $m=2$ this is the
Vapnik--Chervonenkis dimension~\cite{VC}.

The Sauer--Shelah lemma~\cite{Sauer,Shelah,VC} gives the sharp upper
bound $\sum_{i=0}^d\binom{k}{i}$ for the size of a binary family of
dimension at most $d$. Haussler and Long~\cite{HL} studied the analogous
question for larger alphabets. For dimension at most one, Gao, Ma, Rong,
and Tran~\cite[Theorem~1.1]{GMRT} obtained the upper bound
$m+(k-1)\binom m2$. This is linear in $k$ for fixed $m$. When $k=3$,
Theorem~\ref{thm:main} gives the order of the maximum as $m$ grows.

\begin{corollary}
\label{cor:words}
For $k\ge3$ and $m\ge2$, the largest size of a family in $[m]^k$ of
Natarajan dimension at most one is at least
$\lfloor k/3\rfloor T_3(m-1)$. For $k=3$, the maximum is $T_3(m)$.
\end{corollary}

\begin{proof}
Every subset of a shattered set is shattered. Thus the dimension is at
most one precisely when no two-coordinate projection contains a rectangle
$\{a,a'\}\times\{b,b'\}$ with $a\ne a'$ and $b\ne b'$.

For $k=3$, take three disjoint copies of $[m]$ and draw the triangle
$abc$ for each word $(a,b,c)$ in the family. A four-cycle between two
parts would give a rectangle in the corresponding projection. The graph
is therefore admissible, and distinct words give distinct triangles.
Conversely, the triangles of an admissible graph form such a family,
since each projection is contained in the edge set between two parts.

For general $k$, choose $\lfloor k/3\rfloor$ disjoint triples of
coordinates. For each triple, take the $T_3(m-1)$ words on $[m-1]$
given by the preceding construction and fill the remaining coordinates
with $m$. Take the union of these families. The positions of the letters
different from $m$ identify the triple, so the families are disjoint.
A projection within one triple gains at most the isolated pair $(m,m)$.
Every other projection lies in the union of the row and column indexed
by $m$. Neither operation creates a rectangle.
\end{proof}

In \Cref{sec:prelim} we give two counting bounds and describe the graph
between a pair of blocks. We prove Theorem~\ref{thm:main} and
Corollary~\ref{cor:parts} in \Cref{sec:construction}. In \Cref{sec:selection}
we determine which pairs of blocks can be used simultaneously.
We consider a small third part in \Cref{sec:small}.

\section{Preliminaries}
\label{sec:prelim}

\subsection{Two counting bounds}

Let $z(m)$ be the maximum number of edges in a $C_4$-free bipartite
graph with $m$ vertices on each side. In the terminology of
Zarankiewicz~\cite{Zar}, we ask for the maximum number of ones in an
$m$ by $m$ matrix with no $2$ by $2$ submatrix of ones.
Clearly $T(m,1)=z(m)$, since the vertex in the third part can be joined
to all the other vertices. Put
\[
 Z(x):=\frac{x}{2}\bigl(1+\sqrt{4x-3}\bigr)\quad (x\ge1),
 \qquad Z(x):=0\quad (0\le x<1).
\]
We give the usual counting argument of K\H{o}v\'ari, S\'os, and
Tur\'an~\cite{KST} and Reiman~\cite{Reiman} in the form needed here.

\begin{lemma}
\label{lem:bip}
Let a $C_4$-free bipartite graph have parts of sizes $a,b$ and $e$
edges. If $u=(a+b)/2$, then
\begin{equation}
\label{eq:bip}
 e\le b+a\sqrt b,\qquad e\le Z(u)\le u^{3/2}+u.
\end{equation}
\end{lemma}

\begin{proof}
We may assume that $a,b\ge1$. Let $d_1,\ldots,d_b$ be the degrees on
the side of size $b$. Two vertices on the other side have at most one
common neighbour. Counting ordered pairs of distinct neighbours and
applying the Cauchy--Schwarz inequality gives
\[
 \frac{e^2}{b}-e\le\sum_{i=1}^b d_i(d_i-1)\le a(a-1).
\]
Hence $e\le(b+\sqrt{b^2+4ba(a-1)})/2\le b+a\sqrt b$.
Interchanging the two sides gives $e^2-ae\le ab(b-1)$. Averaging this
with $e^2-be\le ab(a-1)$, we obtain
\[
 e^2-ue\le ab(u-1)\le u^2(u-1).
\]
The larger root of the corresponding quadratic equation is $Z(u)$,
which is at most $u^{3/2}+u$.
\end{proof}

In particular, $z(m)\le Z(m)$. Equality holds when $m=p^2+p+1$ for a
prime power $p$. Indeed, take as points and lines the one- and
two-dimensional subspaces of $\mathbb F_p^3$, respectively, with
incidence given by inclusion. There are $(p^3-1)/(p-1)=m$ points,
since each contains $p-1$ nonzero vectors. The same count for nonzero
linear forms gives $m$ lines, as two such forms have the same kernel
precisely when they are scalar multiples.

Each line contains $(p^2-1)/(p-1)=p+1$ points. The lines through a
given point correspond to the one-dimensional subspaces of the quotient
by that point, so there are $p+1$ of them. Two distinct points span a
unique line, and two distinct lines meet in a unique point. Thus the
incidence graph of this projective plane is $C_4$-free and
\[
 z(m)=(p+1)m=Z(m).
\]
For large $m$, choose the largest prime $p$ with
$p^2+p+1\le m$. Then $p\sim\sqrt m$ by the prime number
theorem~\cite[Chapter~6]{MV}. Indeed, for any fixed $0<\varepsilon<1$,
the interval $((1-\varepsilon)x,x]$ contains
$(\varepsilon+o(1))x/\log x$ primes. Adding isolated vertices to the
incidence graph gives $z(m)\ge(p+1)(p^2+p+1)\sim m^{3/2}$.
Together with the upper bound, this gives $z(m)\sim m^{3/2}$.

\begin{lemma}
\label{lem:tri}
Suppose that two parts of an admissible graph span $e$ edges and the
third part has $s$ vertices. If the graph has $t$ triangles, then
\begin{equation}
\label{eq:tri}
 t^2\le e\bigl(t+s(s-1)\bigr),\qquad t\le e+s\sqrt e.
\end{equation}
\end{lemma}

\begin{proof}
Let $d_i$ count the triangles containing the $i$th of the $e$ edges.
Two distinct vertices of the third part have at most one common
neighbour in each of the first two parts. Thus at most one edge forms
a triangle with each of them. It follows that
\[
 \sum_{i=1}^e d_i=t,\qquad
 \sum_{i=1}^e d_i(d_i-1)\le s(s-1).
\]
By Cauchy--Schwarz, $t^2\le e\sum_i d_i^2\le e(t+s(s-1))$. Solving for
$t$ gives $t\le(e+\sqrt{e^2+4es(s-1)})/2\le e+s\sqrt e$.
\end{proof}

Applying the two lemmas to the edges between $A$ and $B$ gives
\begin{equation}
\label{eq:general}
 T(m,\ell)\le Z(m)+\ell\sqrt{Z(m)}.
\end{equation}
Since $Z(m)=m^{3/2}+O(m)$, taking $\ell=m$ gives the upper bound in
Theorem~\ref{thm:main}.

\subsection{Edges between blocks}

Let $q$ be an odd prime power. Each block in our construction is a copy
of the Heisenberg group $\mathbb F_q^2\times\mathbb F_q$ with product
\[
 (u,z)(v,w)=(u+v,z+w+\det(u,v)),
 \qquad \det(u,v)=u_1v_2-u_2v_1.
\]
Bilinearity gives associativity, since in either order the extra terms
in a product of three elements sum to the three pairwise determinants
in their original order. The identity is $(0,0)$ and the inverse of
$(u,z)$ is $(-u,-z)$.

For a bipartite graph on two collections of blocks, call the blocks
on one side \emph{rows} and those on the other side \emph{columns}.
For each pair of blocks that we use, choose $x,f\in\mathbb F_q^\times$.
Join each vertex $g$ in the row to the $q-1$ vertices
\begin{equation}
\label{eq:step}
 gD_{x,f}(s),\qquad D_{x,f}(s):=((xs,-s),fs^2),
 \qquad s\in\mathbb F_q^\times,
\end{equation}
in the column. After cancelling $g$, the coordinate $-s$ distinguishes
these vertices. We always choose the directions $x$ to be distinct
along each row and along each column.

\begin{lemma}
\label{lem:common}
Two distinct vertices in the same row have at most one common neighbour
in all columns together. For vertices $g,g'$ in different rows, write
$g^{-1}g'=((U,V),Z)$. In a column with parameters $(x,f)$ and $(y,h)$
for the two rows, respectively, they have a common neighbour if and only if
\begin{equation}
\label{eq:steps}
 s=\frac{U+yV}{x-y}\ne0,\qquad
 t=\frac{U+xV}{x-y}\ne0,\qquad
 Z=fs^2-ht^2+(x-y)st.
\end{equation}
Such a neighbour is unique in this column.
\end{lemma}

\begin{proof}
A common neighbour satisfies $gD_{x,f}(s)=g'D_{y,h}(t)$. Equivalently,
$g^{-1}g'=D_{x,f}(s)D_{y,h}(t)^{-1}$. Multiplication gives
\[
 U=xs-yt,\qquad V=t-s,\qquad Z=fs^2-ht^2+(x-y)st.
\]
For different rows, $x\ne y$. Substituting $t=s+V$ into the first
equation gives~\eqref{eq:steps}, and the calculation is reversible.

Within one row we have $x=y$ and $f=h$. Since $g\ne g'$, we have
$s\ne t$. Thus $x=-U/V$ determines the column. Now $s-t=-V$ and
$s+t=Z/(f(s-t))$ determine $s,t$, since $q$ is odd.
\end{proof}

Consequently, a four-cycle must use two different rows and two
different columns. Indeed, the first assertion of Lemma~\ref{lem:common}
excludes a repeated row, and the second excludes a repeated column.

\section{The construction}
\label{sec:construction}

Let $q\equiv1\pmod4$ be a prime power and let $S$ be the set of
nonzero squares in $\mathbb F_q$. Choose a nonsquare $d$ and a set $L$
containing one representative of each pair $\{a,-a\}$ in
$\mathbb F_q^\times$. Put $N:=(q-1)/2$. Since $\mathbb F_q^\times$
is cyclic, $-1$ is a square and hence $-d$ is a nonsquare.
We use the elementary properties of finite fields as in~\cite{LN}.

Divide each of $A,B,C$ into $N$ blocks of order $q^3$. The labels in the three parts are
\[
 A:\ a^2\ (a\in L),\qquad B:\ -db^2\ (b\in L),\qquad C:\ r\in S.
\]
Thus the blocks of $A$ and $B$ together use every nonzero field element
exactly once. We first specify the edges to $C$. These edges will
determine which pairs of vertices of $A$ and $B$ have many common
neighbours.

\subsection{Common neighbours in the third part}

For each block with label $i$ in $A\cup B$ and each block $r$ of $C$,
use~\eqref{eq:step} towards $C$ with
\begin{equation}
\label{eq:towards}
 x=\frac{i}{r},\qquad f=x\,\frac{1-dr^2}{1+dr^2}.
\end{equation}
Neither $dr^2$ nor $-dr^2$ is a square, so $f$ is defined and nonzero.
The directions $i/r$ are distinct along any row and any column.

Fix two distinct labels $i,j$ outside $C$. For a displacement
$((U,V),Z)$ between vertices of these blocks, let $Z_r$ denote the
value required of $Z$ by~\eqref{eq:steps} in column $r$, even if one
of the two steps vanishes. We claim that
\begin{equation}
\label{eq:quad}
 (i-j)Z_r=(i+j)UV+\frac{2r}{1+dr^2}(U^2+dijV^2).
\end{equation}
Indeed, with $x=i/r$ and $y=j/r$ we have
\[
 x(U+yV)^2-y(U+xV)^2=(x-y)(U^2-xyV^2).
\]
Substituting $s,t$ from~\eqref{eq:steps} therefore gives
\[
\begin{aligned}
 (x-y)Z_r
 &=\frac{1-dr^2}{1+dr^2}(U^2-xyV^2)+(U+yV)(U+xV)\\
 &=(x+y)UV+\frac{2}{1+dr^2}(U^2+dr^2xyV^2).
\end{aligned}
\]
Multiplication by $r$ proves~\eqref{eq:quad}.

The coefficients $2r/(1+dr^2)$ are distinct. Indeed, equality for
$r,r'\in S$ gives $(r-r')(1-drr')=0$, and $drr'$ is a nonsquare.
If the two blocks are in the same part, $ij$ is a square. Hence
$Z_r=Z_{r'}$ for distinct $r,r'$ implies $U^2=-dijV^2$, which forces
$U=V=0$ since $-dij$ is a nonsquare. Both steps in~\eqref{eq:steps}
would then vanish. By Lemma~\ref{lem:common}, no two vertices of $A$
and no two vertices of $B$ have two common neighbours in $C$.

Now take $i=a^2$ and $j=-db^2$. In this case
\[
 U^2+dijV^2=(U-dabV)(U+dabV).
\]
On the line $U=dabV$, the value of $Z_r$ is independent of $r$.
Putting $V=-w$ in~\eqref{eq:quad} gives
\[
 U=-dabw,\qquad Z_r=dab\,\frac{a^2-db^2}{a^2+db^2}\,w^2.
\]
This is precisely the form of a step in~\eqref{eq:step}.

\subsection{Edges between the first two parts}

For brevity, refer to the blocks with labels $a^2$ and $-db^2$ as
row $a$ and column $b$, respectively. For a set $E\subseteq L\times L$,
use~\eqref{eq:step} from row $a$ to column $b$ whenever $(a,b)\in E$,
with
\begin{equation}
\label{eq:ab}
 x=-dab,\qquad f=f_{ab}:=dab\,\frac{a^2-db^2}{a^2+db^2}.
\end{equation}
Leave the other pairs of blocks empty. Again $f_{ab}$ is defined and
nonzero, and the directions are distinct in each row and column.

\begin{lemma}
\label{lem:extensions}
Every edge between $A$ and $B$ lies in exactly $N-1$ triangles.
\end{lemma}

\begin{proof}
The displacement along such an edge is $((-dabw,-w),f_{ab}w^2)$ for
some $w\ne0$. We have just seen that $Z=Z_r$ for every $r\in S$.
It remains to check the two nonzero conditions in~\eqref{eq:steps}.
Since $U=dabV$ and $V\ne0$, they fail precisely when
\[
 dab+\frac{a^2}{r}=0\qquad\text{or}\qquad dab-\frac{db^2}{r}=0.
\]
The two exceptional values $-a/(db)$ and $b/a$ have product $-1/d$,
a nonsquare. Exactly one of them belongs to $S$. Each of the other
$N-1$ columns of $C$ contains a unique common neighbour.
\end{proof}

We shall keep a pair $(a,b)$ whenever $a^2+db^2$ is a square.
Let $\chi$ be the quadratic character of $\mathbb F_q$, taking values
$1$ on nonzero squares, $-1$ on nonsquares, and $0$ at zero. Put
\[
 M_{ab}:=\chi(a^2+db^2).
\]
All entries are $1$ or $-1$. For any $a,b,e\in L$, choose $c\in L$ to represent
the pair $\{dbe/a,-dbe/a\}$. Then
\begin{equation}
\label{eq:opposite}
 c^2+de^2=\frac{de^2}{a^2}(a^2+db^2),\qquad M_{ce}=-M_{ab}.
\end{equation}
Taking $e=b$ gives an involution on the rows of column $b$ that
reverses the sign, since applying $a\mapsto\pm db^2/a$ twice returns
the representative of $\pm a$. Thus each column has exactly $N/2$
positive entries.

\subsection{Excluding four-cycles}

It remains to check the graph between $A$ and $B$. By
Lemma~\ref{lem:common}, a four-cycle would use a rectangle of block
pairs. We compare the two values of $Z$ prescribed by its columns.

Write $\mathbb F_{q^2}=\mathbb F_q(\theta)$, where $\theta^2=-d$.
For $z=u+\theta v$ with $u,v\in\mathbb F_q$, write
$\bar z=u-\theta v$ and $\operatorname{Re}z=u$. Since $\theta^q$ is a root
of $X^2+d$ and $\theta\notin\mathbb F_q$, we have $\theta^q=-\theta$
and hence $z^q=\bar z$.
A nonzero element $z$ is a square in $\mathbb F_{q^2}$ if and only
if its norm $z\bar z$ is a square in $\mathbb F_q$, since
\[
 (z\bar z)^{(q-1)/2}=z^{(q^2-1)/2}.
\]
Indeed, in a cyclic group of even order the squares are precisely the
elements whose order divides half the group order.
In particular, every element of $\mathbb F_q^\times$ is a square in
$\mathbb F_{q^2}$, whereas $\theta$ is a nonsquare since its norm is
$d$. Associate with each pair $(a,b)$ the element $L_{ab}:=a+\theta b$.
Its norm is $a^2+db^2$, so $L_{ab}$ is a square precisely when $M_{ab}=1$.

\begin{lemma}
\label{lem:compare}
Fix distinct rows $a,c$ and distinct columns $b,e$. For given $U,V$,
let $Z_b,Z_e$ be the values prescribed by~\eqref{eq:steps} and
\eqref{eq:ab} in the two columns. Put
\[
 X:=U-\theta acV,\qquad D:=L_{ab}L_{cb}L_{ae}L_{ce}.
\]
Then
\begin{equation}
\label{eq:compare}
 (a-c)(Z_b-Z_e)=2(b-e)(ac+dbe)\operatorname{Re}\left(\frac{X^2}{D}\right).
\end{equation}
\end{lemma}

\begin{proof}
We first compute $Z_b$. In column $b$ the equations for the two steps
$s,t$ are
\[
 U=-db(as-ct),\qquad V=t-s,\qquad
 Z_b=f_{ab}s^2-f_{cb}t^2-db(a-c)st.
\]
We claim that
\begin{equation}
\label{eq:identity}
 (a-c)Z_b=(a+c)UV+2\operatorname{Re}\left(\frac{bX^2}{L_{ab}L_{cb}}\right).
\end{equation}
Indeed, $X=\theta(aL_{cb}s-cL_{ab}t)$, and hence
\[
 \frac{bX^2}{L_{ab}L_{cb}}
 =-db\left(a^2\frac{L_{cb}}{L_{ab}}s^2-2acst+
               c^2\frac{L_{ab}}{L_{cb}}t^2\right).
\]
Since $UV=db(as^2-(a+c)st+ct^2)$, the coefficient of $s^2$ on the
right of~\eqref{eq:identity} is
\[
 dab\operatorname{Re}\left(\frac{(a+c)L_{ab}-2aL_{cb}}{L_{ab}}\right)
 =dab(a-c)\operatorname{Re}\left(\frac{\overline{L_{ab}}}{L_{ab}}\right)
 =(a-c)f_{ab}.
\]
Here $(a+c)L_{ab}-2aL_{cb}=(a-c)\overline{L_{ab}}$, and the real
part of $\overline{L_{ab}}/L_{ab}$ is $(a^2-db^2)/(a^2+db^2)$.
Interchanging $a$ and $c$ gives $(c-a)f_{cb}$ as the coefficient of
$t^2$. The mixed coefficient is $db(4ac-(a+c)^2)=-db(a-c)^2$.
This proves~\eqref{eq:identity}.

On subtracting the corresponding identity for column $e$, the term
$(a+c)UV$ cancels. The numerator in the difference of the fractions
simplifies since
\[
 bL_{ae}L_{ce}-eL_{ab}L_{cb}
 =b(ac-de^2)-e(ac-db^2)=(b-e)(ac+dbe).
\]
This gives~\eqref{eq:compare}.
\end{proof}

Suppose that the four pairs in $\{a,c\}\times\{b,e\}$ are used and
\begin{equation}
\label{eq:rectangle}
 ac+dbe\ne0,\qquad M_{ab}M_{cb}M_{ae}M_{ce}=1.
\end{equation}
We claim that these four pairs cannot give a four-cycle. Otherwise
$Z_b=Z_e$ for the two vertices in rows $a,c$. We have $X\ne0$,
since $X=0$ would give $U=V=0$ and hence two zero steps.
By~\eqref{eq:compare}, $X^2/D$ has real part zero, so
\[
 X^2\in\theta D\mathbb F_q^\times.
\]
But the sign product in~\eqref{eq:rectangle} is the quadratic
character of the norm of $D$. Thus $D$ is a square in $\mathbb F_{q^2}$,
whereas every element of $\theta D\mathbb F_q^\times$ is a nonsquare.
This is impossible.

If we keep exactly the positive entries of $M$, the sign product is
always $1$. Also $ac+dbe=0$ would give $M_{ce}=-M_{ab}$
by~\eqref{eq:opposite}. Thus both conditions in~\eqref{eq:rectangle}
hold, and the resulting graph is admissible.

\begin{example}
Take $q=5$, $d=2$ and $L=\{1,2\}$. The positive entries are $(1,2)$
and $(2,1)$. For $(a,b)=(1,2)$ and $w=1$, the displacement from $A$
to $B$ is $((1,-1),3)$. Of the two labels $1,4$ in $C$, only $1$ is
excluded. In column $4$ the two parameter pairs are $(4,2)$ and
$(3,4)$, so~\eqref{eq:steps} gives $s=3$, $t=2$ and
\[
 2\cdot3^2-4\cdot2^2+(4-3)\cdot3\cdot2\equiv3\pmod5.
\]
Each edge between $A$ and $B$ is in one triangle. There are $250$
vertices in each part and $2\cdot5^3\cdot4=1000$ triangles.
\end{example}

\subsection{Counting triangles}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $m_q:=Nq^3$ be the size of each part. We have kept $N^2/2$ pairs
of blocks between $A$ and $B$, each with $q^3(q-1)$ edges. Each edge
lies in $N-1$ triangles by Lemma~\ref{lem:extensions}, and each
triangle is counted once. Hence
\[
 T_3(m_q)\ge\frac{N^2}{2}q^3(q-1)(N-1)
 =\frac{q^3(q-1)^3(q-3)}{16}.
\]
Since $m_q\sim q^4/2$, the ratio of the last expression to $m_q^{7/4}$
tends to $2^{7/4}/16=2^{-9/4}$.

For arbitrary sufficiently large $m$, let $p$ be the largest prime at
most $(2m)^{1/8}$ and put $q=p^2$. Then $q\equiv1\pmod4$ and
$p\sim(2m)^{1/8}$ by the prime number theorem. Consequently
$m_q<q^4/2=p^8/2\le m$ and $m_q\sim m$. Adding $m-m_q$ isolated
vertices to each part gives the lower bound. The upper bound follows
from~\eqref{eq:general}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:parts}]
Take an admissible graph with $m$ vertices in each part and $T_3(m)$ triangles. Keep the $\ell$
vertices of $C$ contained in the most triangles. Their average number
of triangles is at least $T_3(m)/m$, and every triangle has exactly
one vertex in $C$. Alternatively, add $\ell-1$ isolated vertices to
the third part of a graph attaining $T(m,1)$. Thus
\[
 \max\left\{z(m),\frac{\ell}{m}T_3(m)\right\}
 \le T(m,\ell)\le Z(m)+\ell\sqrt{Z(m)}.
\]
The upper bound is~\eqref{eq:general}. The lower bound is at least
half the sum of its two terms. The result follows from
$z(m)\sim Z(m)\sim m^{3/2}$ and Theorem~\ref{thm:main}.
\end{proof}

\section{The choice of block pairs}
\label{sec:selection}

In \Cref{sec:construction} we used half of the pairs of blocks between
$A$ and $B$. Can we keep more pairs if we use all the edges
in~\eqref{eq:ab} on each pair? We show that the proportion cannot
exceed $1/2+o(1)$.

\begin{theorem}
\label{thm:selection}
Let $E\subseteq L\times L$. The graph given by~\eqref{eq:ab} on $E$
is $C_4$-free if and only if every rectangle
$\{a,c\}\times\{b,e\}\subseteq E$ with $a\ne c$ and $b\ne e$ satisfies
\[
 ac+dbe\ne0,\qquad M_{ab}M_{cb}M_{ae}M_{ce}=1.
\]
Every such set $E$ has at most $N^2/2+N\sqrt{q/2}$ elements.
\end{theorem}

\subsection{Necessity of the two conditions}

We proved sufficiency in \Cref{sec:construction}. For the converse,
suppose that a rectangle fails one of the conditions. It suffices to
find $U,V$ for which $Z_b=Z_e$ and all four steps in the two columns
are nonzero. Indeed, take any vertex $g$ in row $a$ and the vertex
$g'=g((U,V),Z_b)$ in row $c$. By Lemma~\ref{lem:common} they have a
common neighbour in each of the two columns.

If $ac+dbe=0$, then~\eqref{eq:compare} gives $Z_b=Z_e$ for all $U,V$.
For $U=1$ and $V=0$ the two steps in either column are both
$1/(x-y)\ne0$ in the notation of~\eqref{eq:steps}.

Suppose now that $ac+dbe\ne0$ and the sign product is $-1$.
With $D$ as in Lemma~\ref{lem:compare}, both $\theta$ and $D$ are
nonsquares. Choose $X$ with $X^2=\theta D$. Both $X$ and $\theta X$
give $Z_b=Z_e$ by~\eqref{eq:compare}, since their squares divided by
$D$ are $\theta$ and $-d\theta$, respectively. Each choice determines
a unique pair $U,V$ by writing the chosen element as $U-\theta acV$.

We show that one of these two choices has no zero step. In column $b$,
a step vanishes only when $U=dabV$ or $U=dcbV$. The corresponding
values of $U-\theta acV$ are
\[
 -\theta aL_{cb}V\qquad\text{and}\qquad -\theta cL_{ab}V.
\]
The same calculation applies in column $e$. If both choices fail,
we can therefore number the four corner labels
$L_{ab},L_{cb},L_{ae},L_{ce}$ so that
\[
 X\in\theta L_1\mathbb F_q^\times,\qquad
 \theta X\in\theta L_2\mathbb F_q^\times.
\]
The two corners are distinct since $\theta\notin\mathbb F_q$.
Dividing gives $L_2/L_1\in\theta\mathbb F_q^\times$, so
$\operatorname{Re}(L_2\overline{L_1})=0$. At opposite corners this
real part is $ac+dbe\ne0$. The two corners must therefore share a
row or a column.

Multiplying instead gives
$L_1L_2\in(X^2/\theta)\mathbb F_q^\times=D\mathbb F_q^\times$.
Since $L_1L_2L_3L_4=D$, we obtain $L_3L_4\in\mathbb F_q$.
But the two remaining corners also share a row or a column.
In a common row $x$ the coefficient of $\theta$ in their product is
$x(b+e)$, and in a common column $y$ it is $y(a+c)$. Neither vanishes,
since $L$ contains no pair of opposite elements. This contradiction
proves necessity.

\subsection{Counting the pairs}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:selection}]
For each row $a$, let $B_a:=\{b:(a,b)\in E\}$ and put $n:=|E|$.
On $B_a\cap B_c$, the products $M_{ab}M_{cb}$ are constant. Indeed,
if $a\ne c$ the rectangle condition equates the products at any two
common columns, and if $a=c$ they are all $1$. It follows that
\begin{equation}
\label{eq:overlap}
 2|B_a\cap B_c|\le |B_a|+
 \left|\sum_{b\in B_a}M_{ab}M_{cb}\right|.
\end{equation}
Indeed, the common columns contribute summands of the same sign.
Their number is at most the larger of the counts of positive and negative
summands. These counts add to $|B_a|$, and their difference is the sum
inside the absolute value.

For distinct $\alpha,\beta\in\mathbb F_q$ we have
\[
 \sum_{u\in\mathbb F_q}\chi(u+\alpha)\chi(u+\beta)
 =\sum_{u\ne-\beta}\chi\left(\frac{u+\alpha}{u+\beta}\right)
 =\sum_{v\ne1}\chi(v)=-1.
\]
Indeed, the omitted term is zero, and the fraction takes every value
$v\ne1$ once, at $u=(\alpha-v\beta)/(v-1)$. There are equally many
nonzero squares and nonsquares. For $\alpha=\beta$ the sum is $q-1$.

For fixed $a$, extend the sum over the distinct elements $c^2$ to all
$u\in\mathbb F_q$. The shifts $db^2$ are distinct for $b\in B_a$,
so expanding the square gives
\[
\begin{aligned}
 \sum_{c\in L}\left(\sum_{b\in B_a}M_{ab}M_{cb}\right)^2
 &\le\sum_{u\in\mathbb F_q}
       \left(\sum_{b\in B_a}M_{ab}\chi(u+db^2)\right)^2\\
 &=(q-1)|B_a|-\sum_{\substack{b,e\in B_a\\b\ne e}}M_{ab}M_{ae}\\
 &=q|B_a|-\left(\sum_{b\in B_a}M_{ab}\right)^2\le q|B_a|.
\end{aligned}
\]
Let $d_b$ be the number of pairs of $E$ in column $b$. Then
$\sum_b d_b=n$ and $\sum_{a,c}|B_a\cap B_c|=\sum_b d_b^2$ by counting
ordered pairs of rows in each column. By Cauchy--Schwarz,
$\sum_b d_b^2\ge n^2/N$. On the other hand, the sum of the squares
of the $N^2$ character sums in~\eqref{eq:overlap} is at most
$q\sum_a|B_a|=qn$. A second application of Cauchy--Schwarz bounds
the sum of their absolute values by $N\sqrt{qn}$. Summing
\eqref{eq:overlap} over $a,c$ now gives
\[
 \frac{2n^2}{N}\le2\sum_b d_b^2
 =2\sum_{a,c}|B_a\cap B_c|
 \le Nn+N\sqrt{qn}.
\]
We may assume $n\ge N^2/2$. Dividing by $n$, we get
\[
 \frac{2n}{N}\le N+N\sqrt{\frac qn}\le N+\sqrt{2q}.
\]
It follows that $n\le N^2/2+N\sqrt{q/2}$, as desired.
\end{proof}

\section{A small third part}
\label{sec:small}

Take a $C_4$-free graph with $z(m)$ edges between $A$ and $B$ and join
one vertex of $C$ to all of $A\cup B$. Every other vertex of $C$ can
then have at most one neighbour in each of $A$ and $B$. By joining each
of them to the ends of a fixed edge, we obtain $z(m)+\ell-1$ triangles.
For which values of $\ell$ is this construction optimal?

\begin{samepage}
\begin{theorem}
\label{thm:small}
There are absolute constants $c>0$ and $K>1$ such that, for all
sufficiently large $m$,
\[
\begin{aligned}
z(m)+\ell-1&\le T(m,\ell)\le Z(m)+O(\ell)
&& (1\le\ell\le m^{2/3}),\\
z(m)+c\ell^4m^{-3/2}&\le T(m,\ell)\le Z(m)+O(\ell^4m^{-3/2})
&& (Km^{2/3}\le\ell\le m^{3/4}).
\end{aligned}
\]
If $m=p^2+p+1$ for a sufficiently large prime power $p$, put $h:=\ell-1$.
Then
\[
T(m,\ell)-(p+1)m=
\begin{cases}
h,&0\le h\le p,\\
3h-2p-1,&p+1\le h\le2p,\\
2h-1,&2p+1\le h\le3p-1,\\
3h-3p,&3p\le h\le4p-2.
\end{cases}
\]
\end{theorem}
\end{samepage}

At these projective plane orders, the construction is optimal up to
$\ell=p+1$. Increasing $\ell$ from $p+1$ to $p+2$ adds two triangles.
Since $z(m)=Z(m)=(p+1)m$ in this case, the excess over
$z(m)$ has order $\ell$ for $2\le\ell\le m^{2/3}$ and order
$\ell^4m^{-3/2}$ for $Km^{2/3}\le\ell\le m^{3/4}$.

\subsection{The general bounds}

\begin{proof}[Proof of the general bounds in Theorem~\ref{thm:small}]
The first lower bound follows from the construction above, with $v_0$
denoting the vertex joined to $A\cup B$. For the second we reserve $r$ vertices of each large part for a
separate construction. By Corollary~\ref{cor:parts},
$T(r,\ell-1)\ge c_0\ell r^{3/4}$ for some absolute $c_0>0$ when
$2\le\ell\le r$ and $r$ is large, since $\ell-1\ge\ell/2$.
Choose $0<\eta<1$ with $4\eta^{1/4}\le c_0/2$, take $K$ with
$\eta K^3\ge2$, and put $r:=\lfloor\eta\ell^4/m^2\rfloor$.
In the stated range $2\ell\le\eta\ell^4/m^2\le\eta m$, so
$\ell\le r\le m$ and $r\ge\eta\ell^4/(2m^2)$.

Choose the two reserved sets independently and uniformly. Each edge
survives on the remaining vertices with probability $(1-r/m)^2$, so
some choice leaves at least
\[
(1-r/m)^2z(m)\ge z(m)-2rz(m)/m\ge z(m)-4r\sqrt m
\]
edges, using $z(m)\le2m^{3/2}$. Keep only these edges and join $v_0$
to the two remaining parts. On the reserved sets and $C\setminus\{v_0\}$
take a graph attaining $T(r,\ell-1)$. The two graphs are disjoint, so
their union is admissible. Since $r^{1/4}\sqrt m\le\eta^{1/4}\ell$,
\[
T(m,\ell)\ge z(m)-4r\sqrt m+c_0\ell r^{3/4}
\ge z(m)+(c_0/2)\ell r^{3/4}.
\]
This gives the second bound with $c=(c_0/2)(\eta/2)^{3/4}$.

For the upper bounds, write $T:=T(m,\ell)$ and take a graph attaining
$T$. We may assume $T\ge Z(m)$, since otherwise both bounds follow. For $10^{-3}m^{3/4}<\ell\le m^{3/4}$,
Corollary~\ref{cor:parts} gives $T=O(m^{3/2})=O(\ell^4m^{-3/2})$.
We may therefore suppose that $\ell\le10^{-3}m^{3/4}$, which includes
the first range for large $m$.

We first find a vertex of $C$ adjacent to almost all of $A\cup B$.
For $v\in C$, let $A_v$ and $B_v$ be its sets of neighbours in $A$
and $B$, respectively. Put $u_v:=(|A_v|+|B_v|)/2$ and
$M:=\max_{v\in C}u_v$. Let $D$ consist of those $v$ with $u_v>\sqrt m$.
Write $e(X,Y)$ for the number of edges between $X$ and $Y$.
By~\eqref{eq:bip}, each of $e(D,A)$ and $e(D,B)$ is at most
$m+|D|\sqrt m$. Hence
\[
 \sum_{v\in D}(u_v-\sqrt m)
 =\frac{e(D,A)+e(D,B)}2-|D|\sqrt m\le m.
\]

The triangles through $v$ correspond to the edges between $A_v$ and
$B_v$, so there are at most $Z(u_v)\le u_v^{3/2}+u_v$ of them.
For $v\notin D$ this is at most $m^{3/4}+\sqrt m$. For $v\in D$,
\[
 \frac{u_v^{3/2}-m^{3/4}}{u_v-\sqrt m}
 =\frac{u_v+\sqrt{u_v}\,m^{1/4}+\sqrt m}{\sqrt{u_v}+m^{1/4}}
 \le\sqrt{u_v}+m^{1/4}\le\sqrt M+m^{1/4}.
\]
Thus the excess over $m^{3/4}+\sqrt m$ at $v\in D$ is at most
$(\sqrt M+m^{1/4}+1)(u_v-\sqrt m)$. Summing gives
\[
Z(m)\le T\le\ell(m^{3/4}+\sqrt m)+m(\sqrt M+m^{1/4}+1).
\]
Dividing by $m^{3/2}$ gives $1\le10^{-3}+\sqrt{M/m}+o(1)$, so
$M\ge0.99m$ for large $m$.

Choose $v_0$ with $u_{v_0}=M$ and put
\[
A':=A\setminus A_{v_0},\quad B':=B\setminus B_{v_0},\quad
C':=C\setminus\{v_0\},\quad R:=m-M=\frac{|A'|+|B'|}{2}.
\]
Let $T'$ count the triangles in $A',B',C'$. Every vertex of $C'$
has at most one neighbour in each of $A_{v_0},B_{v_0}$. Hence at most
$\ell-1$ triangles through $C'$ meet both these sets. A triangle
meeting just one of them is determined by its edge from $C'$ to $A'$
or $B'$, so there are at most
$e(A',C')+e(B',C')\le2\ell+2R\sqrt\ell$ such triangles.
At most $Z(m-R)$ triangles contain $v_0$. As
$Z'(x)=\frac12+(6x-3)/(2\sqrt{4x-3})\ge1.4\sqrt m$ on $[0.99m,m]$
for large $m$, the mean value theorem gives
\begin{equation}
T-Z(m)\le3\ell-1.4R\sqrt m+2R\sqrt\ell+T'.
\label{eq:cost}
\end{equation}

By \eqref{eq:bip} and \eqref{eq:tri}, $T'\le Z(R)+\ell\sqrt{Z(R)}$.
If $R<1$, one of $A',B'$ is empty. Otherwise
$Z(R)\le R^{3/2}+R\le0.1R\sqrt m+R$ since $R\le0.01m$, and
$\sqrt{Z(R)}\le2R^{3/4}$. Substitution in~\eqref{eq:cost} gives,
using $1+2\sqrt\ell=o(\sqrt m)$,
\[
T-Z(m)\le3\ell-R\sqrt m+2\ell R^{3/4}
\le3\ell+\frac{27}{16}\ell^4m^{-3/2}.
\]
For the last inequality, put $y=R^{1/4}$. The derivative of
$2\ell y^3-\sqrt m\,y^4$ is $2y^2(3\ell-2\sqrt m\,y)$, so the maximum
occurs at $y=3\ell/(2\sqrt m)$. This gives the second upper bound,
since $\ell^3\ge K^3m^2$ in that range.

For $\ell\le m^{2/3}$ we need a bound that still depends on $R$.
If $R\ge\ell$, then $\sqrt{Z(R)}\le R^{3/4}+R^{1/4}$ by squaring.
Since $\ell R^\alpha\le R\ell^\alpha$ for $0<\alpha<1$, we get
\[
 T'\le0.1R\sqrt m+R+\ell(R^{3/4}+R^{1/4})
 \le0.1R\sqrt m+R+R(\ell^{3/4}+\ell^{1/4}).
\]
If $R<\ell$, assume $a:=|A'|\ge b:=|B'|$ by symmetry. Apply
\eqref{eq:tri} to the edges between $A'$ and $C'$ with $B'$ as the
third part. By~\eqref{eq:bip} there are at most $\ell+a\sqrt\ell$
such edges, so
\[
\begin{aligned}
 T'&\le\ell+a\sqrt\ell+b\sqrt{\ell+a\sqrt\ell}\\
   &\le\ell+(a+b)\sqrt\ell+b\sqrt a\,\ell^{1/4}
    \le\ell+2R\sqrt\ell+R\ell^{3/4}.
\end{aligned}
\]
Here $b\sqrt a=\sqrt{ab}\sqrt b\le R^{3/2}\le R\sqrt\ell$.
In both cases $\ell^{3/4}\le\sqrt m$ gives
$T'\le\ell+(1.1+o(1))R\sqrt m$. In~\eqref{eq:cost} the coefficient
of $R\sqrt m$ is now at most $-1.4+1.1+o(1)\le-1/5$. Thus
\begin{equation}
T-Z(m)\le4\ell-\tfrac15R\sqrt m.
\label{eq:stability}
\end{equation}
This proves the first upper bound.
\end{proof}

\subsection{The exact values}

Let $T:=T(m,\ell)$, $m=p^2+p+1$ and $0\le h=\ell-1\le4p-2$, where $p$ is a
sufficiently large prime power. We show that
\begin{equation}
T-z(m)=\max\{h,\min(3h-2p-1,2h-1),3h-3p\}.
\label{eq:envelope}
\end{equation}
The three terms correspond to three choices of the neighbourhood of
$v_0$. To prove the upper bound we need the following estimate for
Zarankiewicz numbers near the order of a projective plane. We include
the argument of Dybizba\'nski, Dzido, and
Radziszowski~\cite[Theorem~3]{DDR} in the form needed here. See also
Dam\'asdi, H\'eger, and Sz\H{o}nyi~\cite{DHS} and
Davies~\cite[Corollary~6]{Davies}.

\begin{lemma}
\label{lem:near}
For $1\le u\le3$ and $0\le v\le u$, a $C_4$-free bipartite graph
with parts of sizes $m-u,m-v$ has at most $z(m)-(u+v)p$ edges.
For $u=1,2$ this bound can be reduced by one.
\end{lemma}

\begin{proof}
From the part of size $m-v$ choose $t$ vertices of largest degree,
where $t=m-up$ for $u=1,2$ and $t=m-3p+1$ for $u=3$.
Let $E$ be the sum of their degrees. For each vertex $x$ in the other
part let $d_x$ be its number of chosen neighbours. Put $k:=p+1-u$.
Counting ordered pairs of chosen vertices and using
$(d_x-k)(d_x-k-1)\ge0$ gives
\[
t(t-1)\ge\sum_x d_x(d_x-1)\ge2kE-k(k+1)(m-u).
\]
If $E\ge(p+1)t$, then $2k(p+1)t-k(k+1)(m-u)-t(t-1)\le0$.
For $u=1,2,3$, the left side equals $2p,2(p-1),2(p-3)$, respectively,
a contradiction. Thus $E\le(p+1)t-1$. Some chosen vertex has degree
at most $p$, so every unchosen vertex in the same part does as well.
The total is at most $(p+1)t-1+p(m-v-t)=p(m-v)+t-1$, as claimed.
\end{proof}

\begin{proof}[Proof of the exact formula in Theorem~\ref{thm:small}]
We first prove the upper bound in~\eqref{eq:envelope}.
Take a graph attaining $T$ and choose $v_0$ as in the preceding
subsection. Let $u:=|A'|$ and $v:=|B'|$, where we may assume $u\ge v$. Since
$T\ge z(m)+h$ and $\ell\le m^{2/3}$, \eqref{eq:stability} gives
$j:=u+v=2R\le10(3h+4)/\sqrt m<120$. Write $e_0$ for the number
of triangles through $v_0$. By \eqref{eq:bip},
\[
e_0\le Z(m-j/2)=z(m)-\tfrac34jp+O(1),
\]
since $Z'(x)=3p/2+O(1)$ for $m-60\le x\le m$.
For $1\le u\le3$ we can also apply Lemma~\ref{lem:near} to the graph
between the two neighbourhoods of $v_0$.

At most $\binom u2+\binom v2$ vertices of $C'$ have two neighbours
in $A'$ or two in $B'$, since no pair can be repeated. Each such
vertex lies in at most $(u+1)(v+1)=O(1)$ triangles. Every other
vertex has at most two neighbours on each side, so lies in at most
three triangles, as four would give a $C_4$ between $A$ and $B$.

If $u=v=0$, each vertex of $C'$ contributes at most one triangle.
If $u\ge1$ and $v=0$, all but $O(1)$ vertices contribute at most two.
For $u=1$ there are no exceptions and Lemma~\ref{lem:near} gives
$T-z(m)\le2h-p-1$. For $u\ge2$ we get the same bound since
$e_0\le z(m)-3p/2+O(1)$. Now $2h-p-1\le h$ for $h\le p$ and
$2h-p-1\le\min(3h-2p-1,2h-1)$ for $h\ge p+1$.

Suppose $u=v=1$, say $A'=\{x\}$ and $B'=\{y\}$. There are no
exceptions, so $T-z(m)\le3h-2p-1$ by Lemma~\ref{lem:near}.
Let $k$ be the number of vertices of $C'$ contributing three triangles. If $k=0$,
we already have $T\le e_0+2h\le z(m)+2h-1$. Otherwise each of the
$k$ vertices must have two neighbours on each side, say $x,a_i$ and
$y,b_i$. The $a_i$ are distinct since the vertices already share $x$,
and similarly the $b_i$ are distinct. If $xy$ is present, each vertex needs
at least one of $xb_i,a_i y$, since $xy$ and $a_i b_i$ alone account
for at most two triangles. Together with $xy$ this gives at least
$k+1$ distinct edges that are not counted by $e_0$.
If $xy$ is absent, both $xb_i$ and $a_i y$ are needed for each $i$,
giving $2k\ge k+1$ such edges. In either case,
\[
T\le e_0+2h+k\le z(m)-k-1+2h+k=z(m)+2h-1.
\]

It remains to consider $v\ge1$ and $j\ge3$. If $j=3$, then
$(u,v)=(2,1)$ and $e_0\le z(m)-3p-1$ by Lemma~\ref{lem:near}.
There is at most one exceptional vertex. It has at most three
neighbours in $A$ and two in $B$. At most one of the three can be
adjacent to both neighbours in $B$, so it contributes at most
$2+1+1=4$ triangles. Thus $T-z(m)\le3h-3p$. For $j=4$ we have
$u\le3$, so $e_0\le z(m)-4p$ by the lemma. For $j\ge5$ we have
$e_0\le z(m)-15p/4+O(1)$. In either case, even including the $O(1)$
triangles at exceptional vertices, $T-z(m)\le3h-3p$ for large $p$.

We now give constructions attaining the three terms in~\eqref{eq:envelope}.
Take the points and lines of a projective plane of order $p$ as
$A,B$, with incidence as adjacency. The first construction gives
$z(m)+h$ triangles. For the other two terms in \eqref{eq:envelope}
assume $h\ge1$. Choose a point $P$ and $r\in\{1,2\}$ lines
$L_1,\ldots,L_r$ through $P$. Join $v_0$ to all vertices except
$P,L_1,\ldots,L_r$ in the two large parts. This removes
$(r+1)(p+1)-r$ incidences, counting $PL_i$ only once, so $v_0$
lies in $z(m)-(r+1)p-1$ triangles.

For $r=2$, choose $Q_*\in L_1\setminus\{P\}$ and a line $M_*\ne L_1$
through $Q_*$. Give one vertex of $C'$ the neighbourhood
$\{P,Q_*,L_1,L_2,M_*\}$. It contains four incidences, since $P$
lies on both chosen lines and $Q_*$ lies on $L_1,M_*$.

For either $r$, form neighbourhoods $\{P,Q,L_i,M\}$ with three
incidences each.
\begin{enumerate}
\item[(i)] For every line $M$ through $P$ other than the $L_i$, choose
$r$ distinct points of $M\setminus\{P\}$, one as $Q$ for each $i$.
The incidences are $PL_i,PM,QM$.
\item[(ii)] For each $i$ and each $Q\in L_i\setminus\{P\}$, choose
a line $M\ne L_i$ through $Q$. For $r=2$, omit $Q_*$ and avoid $M_*$,
leaving at least $p-1$ choices. The incidences are $PL_i,QL_i,QM$.
\end{enumerate}
The points $Q$ are all distinct. Indeed, the lines in (i) meet only
at $P$ and their chosen points lie off all the $L_i$. For fixed $i$,
the lines $M$ are also distinct. Those in (i) pass through $P$,
whereas those in (ii) avoid $P$ and meet $L_i$ only at $Q$.
For different indices the only possible common line is $M$.
Since $Q_*,M_*$ are excluded, the special vertex shares only $P,L_i$
with each such neighbourhood. Also $v_0$ shares at most one point
and one line with each neighbourhood. Thus the graph is admissible.

For $r=1$, use as many as possible of the $2p$ neighbourhoods in
(i) and (ii). This is the most that can give three triangles for
this choice of $v_0$, since either $Q\in L_1$ or $P\in M$ is necessary,
and neither $Q$ nor $M$ can be repeated. For every remaining vertex
take $\{P,Q,L_1,M\}$ with $Q\in M$, $Q\notin L_1$ and $P\notin M$,
using a new $Q,M$ each time. At most $p+1+h-1\le5p-2$ points and as
many lines are forbidden at each step. Together they cover at most
$(10p-4)(p+1)<m(p+1)$ incidences for large $p$. Hence such a pair
exists and gives just two triangles. The excess over $z(m)$ is
\[
-2p-1+2h+\min(h,2p)=\min(3h-2p-1,2h-1).
\]
For $r=2$, (i) and (ii) give $2(p-1)+(2p-1)=4p-3$ neighbourhoods.
Use any $h-1$ of them together with the special vertex. This gives an
excess of $-3p-1+4+3(h-1)=3h-3p$, proving \eqref{eq:envelope}.

Up to $h=2p$ the middle term in \eqref{eq:envelope} is $3h-2p-1$.
It exceeds $3h-3p$ and first exceeds $h$ at $h=p+1$. For $h>2p$
the middle term is $2h-1\ge h$, and $3h-3p$ first exceeds it at
$h=3p$. This gives the four ranges in Theorem~\ref{thm:small}.
\end{proof}

\section{Further questions}

Does $T_3(m)/m^{7/4}$ converge? Theorem~\ref{thm:selection} concerns
the choice of the line $U=dabV$ in every pair of blocks. Taking the
other line $U=-dabV$ amounts to replacing $(x,f)$ by $(-x,-f)$
in~\eqref{eq:ab}. Can we improve the lower bound in
Theorem~\ref{thm:main} by choosing the line separately for each pair?

For $m=p^2+p+1$ with $p$ a prime power, what is the order of
$T(m,\ell)-z(m)$ when $m^{2/3}<\ell<Km^{2/3}$? It would also be
interesting to extend the exact formula in Theorem~\ref{thm:small}
beyond $\ell=4p-1$.

Let $T_k(m)$ denote the maximum number of copies of $K_k$ in a
$k$-partite graph with $m$ vertices in each part and no four-cycle
between any two parts. As in the proof of Corollary~\ref{cor:words},
this is the largest size of a family in $[m]^k$ of Natarajan dimension
at most one. Each word gives a clique in the projection graphs, and
the family of all cliques has no rectangle in any projection.

In an extremal graph let $d_Q$ count the vertices of the last part
extending a given $(k-1)$-clique $Q$ in the first $k-1$ parts.
Two vertices of the last part have at most one common neighbour in each
earlier part, so they extend at most one common clique. Thus
$\sum_Q d_Q(d_Q-1)\le m(m-1)$. By Cauchy--Schwarz,
\[
 T_k(m)^2=\left(\sum_Q d_Q\right)^2
 \le T_{k-1}(m)\sum_Q d_Q^2
 \le T_{k-1}(m)\bigl(T_k(m)+m(m-1)\bigr).
\]
Solving as in Lemma~\ref{lem:tri} gives
\[
 T_k(m)\le T_{k-1}(m)+m\sqrt{T_{k-1}(m)}\qquad(k\ge4).
\]
In particular, $T_4(m)=O(m^{15/8})$. Adding a fourth part with one
vertex adjacent to all three original parts and $m-1$ isolated vertices
extends each triangle to a $K_4$. Hence $T_4(m)\ge T_3(m)=\Omega(m^{7/4})$.
Can the exponent $15/8$ be attained?

\end{document}